\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{amssymb}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{newunicodechar}
\newcommand{\uc}[1]{\makebox[\fontcharwd\font`0][c]{\ensuremath{#1}}}
\newunicodechar{→}{\uc{\rightarrow}}
\newunicodechar{ℕ}{\uc{\mathbb{N}}}
\newunicodechar{λ}{\uc{\lambda}}
\newunicodechar{⁺}{\uc{{}^{+}}}
\newunicodechar{×}{\uc{\times}}
\newunicodechar{∘}{\uc{\circ}}
\newunicodechar{≅}{\uc{\cong}}
\newunicodechar{≡}{\uc{\equiv}}
\newunicodechar{≢}{\uc{\not\equiv}}
\newunicodechar{Σ}{\uc{\Sigma}}
\newunicodechar{Π}{\uc{\Pi}}
\newunicodechar{γ}{\uc{\gamma}}
\newunicodechar{₀}{\uc{{}_{0}}}
\newunicodechar{₁}{\uc{{}_{1}}}
\newunicodechar{₂}{\uc{{}_{2}}}
\newunicodechar{₃}{\uc{{}_{3}}}
\newunicodechar{₄}{\uc{{}_{4}}}
\usepackage{fancyvrb}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Semisimplicial towers with truncated fibres in cubical type theory},
  pdfauthor={Eric Makoto Schmid Jr.}}
\DefineVerbatimEnvironment{code}{Verbatim}{fontsize=\footnotesize,
  xleftmargin=1em, baselinestretch=0.96}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\U}{\mathcal U}
\newcommand{\N}{\mathbb N}
\newcommand{\faces}[2]{\mathsf I(#1,#2)}
\newcommand{\Coh}[1]{\mathsf{Coh}_{#1}}
\newcommand{\stepU}[1]{\mathsf{stepU}_{#1}}
\newcommand{\stepT}[1]{\mathsf{stepT}_{#1}}
\newcommand{\start}[1]{\mathsf{start}_{#1}}
\newcommand{\strict}[1]{\mathsf{strict}_{#1}}
\newcommand{\src}[1]{\texttt{#1}}
\newcommand{\formal}[1]{\par\smallskip\noindent{\small\raggedright\emph{Formalisation.} #1.\par}\smallskip}
\newcommand{\iso}{\cong}
\title{Semisimplicial towers with truncated fibres\\in cubical type theory}
\author{Eric Makoto Schmid Jr.}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
The definition of semisimplicial types by a single internal recursion is
a well-known open problem of homotopy type theory. We treat the case of
truncated fibres in cubical type theory, by a construction that is
uniform in the dimension of the coherence data. A \emph{state} is a
presheaf on the category of face maps which is functorial up to coherent
homotopy, the coherence cells being cubes whose boundaries hold
judgementally. The extension of a state by a family over its matching
object is given by a single formula in every dimension; it sends a state
with cells up to dimension \(n\) to one with cells up to dimension
\(n-1\), and every boundary condition on the new cells holds by
computation, so that no coherence law requires a separate proof. When
the fibres of the new family have h-level \(D\), the missing cell of top
dimension exists, and states with cells up to dimension \(D\) are closed
under extension; no hypothesis is imposed on the layers already
constructed. For each \(k\in\{-1,\dots,4\}\) we obtain towers
\(T:\N\to\U_1\) satisfying
\(T_{n+1}=\sum_{X:T_n}(M_n X\to\U_{\leq k})\) judgementally for a
variable \(n\), over arbitrary points, or over arbitrary points, edges
and triangles. The first three matching objects are shown to be
isomorphic to explicitly defined types of boundaries. The construction
is a schema in the truncation level: the records of states and the
extension maps are generated separately for each level, and we do not
obtain a statement quantified internally over the level. We also
describe a variant based on a higher inductive resolution of the face
maps, for which the tower equation holds with arbitrary fibres but the
matching objects acquire spurious paths, and we prove that the
resolution has distinct parallel paths. The development is formalised
in Cubical Agda. The problem for arbitrary fibres remains open.
\end{abstract}

\section{Introduction}

\subsection{The problem}

A semisimplicial type truncated at dimension two consists of a type of
points, a family of edges over pairs of points, and a family of
triangles over triples of points equipped with three edges. For every
externally fixed \(n\) the type of such data up to dimension \(n\) can
be written down. The \emph{problem of semisimplicial types}, raised
during the special year on univalent foundations at the Institute for
Advanced Study~\cite{ufias}, asks for a family \(S:\N\to\U_1\) indexed
by the internal natural numbers such that \(S_{n+1}\) is equivalent to
the type of pairs of an \(X:S_n\) and a family of small types over the
type of boundaries of \(n\)-simplices in \(X\). In the type theory of
the book~\cite{hott} this is open. The difficulty is that restriction
of a labelled boundary along a face map is functorial only up to a
path, the types of the labels of the next dimension depend on that
path, and proving the next instance of functoriality requires a
coherence between such paths, and so on without
end~\cite[\S9.2]{kraus}.

\subsection{Contributions}

We work in cubical type theory as implemented by Cubical
Agda~\cite{cchm,cubical-agda}. Everything stated as a theorem or
proposition below is a named definition of a development that is
checked with the flags \src{--cubical --safe}, without postulates;
Section~\ref{sec:formal} gives the details. Claims that are only
argued are marked as such.

\begin{enumerate}
\item \emph{Face maps with strict laws}
(Propositions~\ref{prop:faces} and~\ref{prop:enum}). The category of
face maps is presented with function composition, so that the
associativity and unit laws hold by computation; its hom-types are
sets, isomorphic to types of codes, and products over them are finite
products.
\item \emph{Coherent states} (Definition~\ref{def:coh}). For each
external \(D\leq 7\), a record \(\Coh D\) of presheaves on the face
maps with coherence cells of dimensions \(1,\dots,D\), which are cubes
whose faces are given by composing two adjacent maps or by applying
the cell of the tail to the cell of the head.
\item \emph{One uniform step} (Theorem~\ref{thm:stepU}). For
\(n=1,\dots,7\), a map \(\stepU n:\Coh n\to\Coh{n-1}\) that adds an
\emph{arbitrary} family over the matching object. The new cell of a
chain of \(m\) maps is obtained from the old cell of a chain of \(m+1\)
maps by one formula.
\item \emph{Truncated fibres} (Theorem~\ref{thm:stepT}). For
\(D=1,\dots,6\), if the new family has fibres of h-level \(D\), the
step is a map \(\stepT D:\Coh D\to\Coh D\). The hypothesis is on the
new fibres only.
\item \emph{Towers} (Theorem~\ref{thm:tower} and
Proposition~\ref{prop:cap}). For each such \(D\), towers whose
successor equation holds by reflexivity for a variable index, with
arbitrary points, or arbitrary points and edges, or arbitrary points,
edges and triangles, below the truncated layers; and, over any stage,
\(D+2\) further layers of arbitrary types, as data.
\item \emph{Matching objects} (Theorems~\ref{thm:e}, \ref{thm:levels}
and~\ref{thm:stage3}, Proposition~\ref{prop:data}). The first three
matching objects are isomorphic to boundaries defined without face
maps, and the fourth to the strict Reedy formula (for \(k\geq 0\)).
\item \emph{A resolution by a higher inductive type}
(Theorems~\ref{thm:res} and~\ref{thm:junk}). A second step, for
arbitrary fibres, with labels stored over a higher inductive
resolution \(W\) of the face maps; and a proof that \(W\) has two
distinct parallel paths. We present this as an illustration of why
truncation or higher cells are needed, not as a solution.
\end{enumerate}

We do not obtain semisimplicial types with arbitrary fibres.
Section~\ref{sec:limits} states the limits of the result and explains
why the method does not reach the general case.

\subsection{Relation to the earlier paper}

In~\cite{towers} the author constructed, in intensional type theory
with a univalent universe and no cubical features, a tower with
arbitrary points, edges and triangles and families of \(4\)-types in
every higher dimension, together with sharpness results for the
encoding used there. That construction maintains contractible types of
restriction operations, obtained from three successive ``tests'', and
the coherence laws needed for the third test are established by separate arguments. The
tower \src{Strict3} at \(D=6\) of the present paper has the same
shape: three arbitrary layers and families of \(4\)-types above. It is
obtained differently: cells are cubes with definitional boundaries,
there is one formula for the extension in all dimensions, and no
coherence law requires a separate proof. The two results are not
interchangeable.
The earlier theorem is a statement of the type theory of the
book~\cite{hott} with a univalent universe, and uses neither higher
inductive types nor cubical primitives. It includes restriction laws up to the cocycle condition, a comparison of
each successor with ordinary dependent labels at every arity, an
extension of every prefix to an infinite sequence, and sharpness of
the bound for its encoding. The present one is a statement of cubical
type theory, includes the lower truncation levels and a tower from
arbitrary points only, has a successor equation that holds
definitionally, and proves no sharpness.

\subsection{Related work}

\paragraph{Extensions of the theory.}
Herbelin~\cite{herbelin} gave a construction under uniqueness of
identity proofs; Herbelin and Ramachandra~\cite{herbelin-ramachandra}
reorganised it by iterated parametricity, again at the level of sets,
and observed that each further truncation level requires one further
coherence condition. Two-level type theory~\cite{ack,acks} and the
logic-enriched theory of Part and Luo~\cite{part-luo} add a strict
equality. Kolomatskaia and Shulman~\cite{ks} give a coinductive
definition in displayed type theory. Kraus's thesis~\cite{kraus}
analyses the regress of coherences recalled above.

\paragraph{Constructions from one axiom.}
Aberl\'e~\cite{aberle} constructs \(\infty\)-semicategories and
semisimplicial types from the universe instance of Lord's
parametricity axiom~\cite{lord}. Buchholtz gives a construction from a
uniformity hypothesis for an interval~\cite{buchholtz-uniform} and
another from the axiom of choice together with the principle that sets
cover~\cite{buchholtz-classical}, and Huhnin gives one in Cubical Agda
from a principle equivalent to parametricity~\cite{huhnin}. Shulman and
Kolomatskaia derive from Aberl\'e's idea a coinductive definition of
\((\infty,1)\)-semicategories in displayed type
theory~\cite{shulman-shortest,kolomatskaia-gist}. The present paper uses no such axiom;
the price is a truncation bound. The formulation of states that carry
their composition cells as data was arrived at through experiments with
the construction of~\cite{buchholtz-classical}, whose states carry a
composition law and a tetrahedron law for names. The present development
is independent of that library and uses none of its code.

\paragraph{Homotopy-coherent diagrams.}
The cells of Definition~\ref{def:coh} have the shape of a
homotopy-coherent diagram in the sense of Vogt~\cite{vogt} and
Cordier~\cite{cordier}: a chain of \(n\) composable maps is sent to an
\((n-1)\)-cube whose faces are obtained by composing two adjacent maps
or by splitting the chain. The indexing of coherence data by cubes
goes back to the \(W\)-construction of Boardman and
Vogt~\cite{boardman-vogt}. We impose no conditions on identity maps.
We use this shape as a definition inside type theory and do not prove
any comparison with the external notions.

\subsection{Conventions}

\(\U\) is the lowest universe (\src{Type} in the sources) and
\(\U_1\) the next. Paths are those of cubical type theory; \(x\equiv
y\) is the path type and \src{PathP} the type of paths over a line of
types, whose end points are definitional. A type has h-level \(0\) if
it is contractible, \(1\) if it is a proposition, and \(D+2\) if its
path types have h-level \(D+1\) (\src{isOfHLevel}); thus h-level
\(D\) means \((D-2)\)-type, and we write \(k=D-2\). An
\emph{isomorphism} \(A\iso B\) is a map with a two-sided inverse and
both round-trip paths (the record \src{\_≅\_} of \src{Prelude}). We
say ``by computation'' or ``by reflexivity'' when the Agda proof is
\src{refl}. Code excerpts are quoted from the sources; only line
breaks and indentation have been changed. An excerpt may leave out
intervening lines (comments, \src{open} statements) and may put
together declarations from consecutive modules. Arity counts vertices: a
simplex of arity \(d\geq 1\) has dimension \(d-1\).

\section{Face maps}\label{sec:faces}

Let \(\faces dm\) be the type of strictly increasing maps from the
finite ordinal with \(d\) elements to the one with \(m\) elements. As
in~\cite{towers}, a map is stored as a function together with a proof
of strict monotonicity, and the proofs are composed as functions as
well (\src{Faces.agda}):

\begin{code}
record Hom (d m : ℕ) : Type where
  constructor hom
  field
    map : Fin d → Fin m
    mono : Mono d m map

-- s ∘ l : first l, then s.
_∘_ : {k d m : ℕ} → Hom d m → Hom k d → Hom k m
s ∘ l = hom (λ x → map s (map l x)) (λ x y h → mono s (map l x) (map l y) (mono l x y h))
\end{code}

Here \src{Fin n} is \(\sum_{k:\N}k<n\) with \(k<n\) defined by
recursion, and \src{Mono d m f} is the type of functions taking
\(x,y\) and a proof of \(x<y\) to a proof of \(f x<f y\).

\begin{proposition}\label{prop:faces}
For composable face maps, \((s\circ l)\circ t\equiv s\circ(l\circ
t)\), \(\mathsf{id}\circ s\equiv s\), \(s\circ\mathsf{id}\equiv s\)
and \(((s\circ l)\circ t)\circ r\equiv s\circ(l\circ(t\circ r))\),
each by reflexivity.
\end{proposition}
\formal{\src{assoc}, \src{idl}, \src{idr}, \src{assoc4}}

\begin{proof}
Composition of functions is associative and unital by \(\beta\) and
\(\eta\), and \src{Hom} is a record with \(\eta\).
\end{proof}

This is what makes the types of the cells in the next section well
formed without transports between hom-types.

\begin{proposition}\label{prop:enum}
Let \src{Thin d m} be the type of codes defined by recursion, with
\src{Thin 0 m} the unit type, \src{Thin (d+1) 0} empty and
\src{Thin (d+1) (m+1)} the sum of \src{Thin d m} and
\src{Thin (d+1) m}.
\begin{enumerate}
\item \src{ThinHom}: \(\src{Thin d m}\iso\faces dm\) for all \(d,m\).
\item \src{isSetHom}: \(\faces dm\) is a set.
\item \src{code-path}: two face maps with equal codes are equal.
\item \src{ΠHom}: for \(P:\faces dm\to\U\), the type
\(\prod_{t:\faces dm}P(t)\) is isomorphic to an iterated binary
product \src{Prod d m} indexed by the codes.
\end{enumerate}
\end{proposition}
\formal{\src{Enum.agda}}

\begin{proof}
A code records, vertex by vertex of the target, whether it is kept or
skipped. The map from codes to face maps is by recursion; its inverse
inspects the image of the first vertex. One round trip is proved
pointwise on values, using that monotonicity is a proposition. For
(4), a product over a sum is a binary product, and a product over the
empty type is the unit; \src{Prod} drops the factor of an empty
summand. For the instances used below, \src{Prod 1 2 P} and
\src{Prod 2 3 P} reduce by computation to products of two and three
factors.
\end{proof}

By (3), an equation between closed face maps such as ``the first
vertex of the edge \(02\) is the vertex \(0\)'' is proved by
\src{code-path \_ \_ refl}: the type checker computes both codes. An
incorrect incidence would be rejected.

\section{Coherent states}\label{sec:coh}

A state is a presheaf on the face maps whose functoriality holds up to
specified cells. Rows are indexed by arities, and restriction is
contravariant: for \(s:\faces qp\) there is \(F_s:L_p\to L_q\).

\begin{definition}
\label{def:coh}
Let \(D\geq 0\) be an external natural number. A \emph{state of level
\(D\)} consists of
\begin{itemize}
\item a family \(L:\N\to\U\) of \emph{rows} and maps \(F_s:L_p\to
L_q\) for \(s:\faces qp\);
\item for each \(n\) with \(2\leq n\leq D+1\), each chain of face maps
\(s_j:\faces{p_j}{p_{j-1}}\) (\(1\leq j\leq n\)) and each \(a:L_{p_0}\),
an \((n-1)\)-dimensional cube \(K_n(s_1,\dots,s_n;a)\) in \(L_{p_n}\),
whose faces in the direction \(j\) (\(1\leq j\leq n-1\)) are
\begin{align}
\partial^0_j K_n(s_1,\dots,s_n;a)&=
  K_{n-1}(s_1,\dots,s_j\circ s_{j+1},\dots,s_n;a),\label{eq:face0}\\
\partial^1_j K_n(s_1,\dots,s_n;a)&=
  K_{n-j}\bigl(s_{j+1},\dots,s_n;\,K_j(s_1,\dots,s_j;a)\bigr),\label{eq:face1}
\end{align}
where \(K_1(s;a)=F_s(a)\). In~\eqref{eq:face1} the inner cell is
applied to the first \(j-1\) coordinates and the outer cell to the last
\(n-1-j\).
\end{itemize}
The type of states of level \(D\) is the record \(\Coh D:\U_1\)
(\src{Coh0}, \dots, \src{Coh7}); \(\Coh D\) consists of a field of
type \(\Coh{D-1}\) and the cell \(K_{D+1}\).
\end{definition}
\formal{\src{Coherent/C0}, \dots, \src{Coherent/C7}}

Formally, Definition~\ref{def:coh} exists for \(D\leq 7\): each record
is a generated module, and the description for general \(D\) is a
description of the generator (Section~\ref{sec:formal}). The cube
\(K_n\) is written as a nested \src{PathP}, so that every face is a
definitional end point. The first three records are:

\begin{code}
record Coh0 : Type₁ where
  field
    L : ℕ → Type
    F : {p0 p1 : ℕ} → Hom p1 p0 → L p0 → L p1

record Coh1 : Type₁ where
  field
    low1 : Coh0
  open Coh0 low1 public
  field
    K2 : {p0 p1 p2 : ℕ} (s1 : Hom p1 p0) (s2 : Hom p2 p1) (a : L p0)
       → PathP (λ j1 → L p2) (F (s1 ∘ s2) a) (F s2 (F s1 a))

record Coh2 : Type₁ where
  field
    low2 : Coh1
  open Coh1 low2 public
  field
    K3 : {p0 p1 p2 p3 : ℕ} (s1 : Hom p1 p0) (s2 : Hom p2 p1) (s3 : Hom p3 p2) (a : L p0)
       → PathP (λ j1 → PathP (λ j2 → L p3) (K2 s1 (s2 ∘ s3) a j1) (F s3 (K2 s1 s2 a j1)))
               (K2 (s1 ∘ s2) s3 a) (K2 s2 s3 (F s1 a))
\end{code}

\paragraph{Dimension 1.} \(K_2(s_1,s_2;a)\) is a path
\(F_{s_1\circ s_2}(a)\equiv F_{s_2}(F_{s_1}(a))\): restriction along a
composite is restriction in two steps.

\paragraph{Dimension 2.} \(K_3(s_1,s_2,s_3;a)\) is a square with
sides
\[
\begin{array}{ll}
\partial^0_1=K_2(s_1\circ s_2,s_3;a), &
\partial^1_1=K_2(s_2,s_3;F_{s_1}a),\\[2pt]
\partial^0_2=K_2(s_1,s_2\circ s_3;a), &
\partial^1_2=F_{s_3}\bigl(K_2(s_1,s_2;a)\bigr).
\end{array}
\]
Read as an equation between composites of paths, it says
\(K_2(s_1s_2,s_3;a)\cdot F_{s_3}(K_2(s_1,s_2;a))
=K_2(s_1,s_2s_3;a)\cdot K_2(s_2,s_3;F_{s_1}a)\), which is the cocycle
condition for the comparison paths in~\cite[Theorem~1.1(3)]{towers}.
The square is well typed because \((s_1\circ s_2)\circ s_3\) and
\(s_1\circ(s_2\circ s_3)\) are the same face map by computation.

\paragraph{Dimension 3.} \(K_4(s_1,s_2,s_3,s_4;a)\) is a cube with the
six faces
\[
\begin{array}{ll}
\partial^0_1=K_3(s_1\circ s_2,s_3,s_4;a), &
\partial^1_1=K_3(s_2,s_3,s_4;F_{s_1}a),\\[2pt]
\partial^0_2=K_3(s_1,s_2\circ s_3,s_4;a), &
\partial^1_2=K_2\bigl(s_3,s_4;K_2(s_1,s_2;a)\bigr),\\[2pt]
\partial^0_3=K_3(s_1,s_2,s_3\circ s_4;a), &
\partial^1_3=F_{s_4}\bigl(K_3(s_1,s_2,s_3;a)\bigr),
\end{array}
\]
as in the field \src{K4} of \src{Coh3}.

\paragraph{In general.} The face \(\partial^0_j\) composes the
\(j\)-th and \((j+1)\)-st maps; the face \(\partial^1_j\) cuts the
chain after the \(j\)-th map and applies the cell of the tail
\((s_{j+1},\dots,s_n)\) along the cell of the head
\((s_1,\dots,s_j)\). The top cell of \(\Coh 7\) is a \(7\)-cube for
chains of eight maps.

\begin{remark}\label{rem:units}
A state has no cell relating \(F_{\mathsf{id}}\) to the identity. The
identity maps are face maps like any other and occur in chains, but no
unit law is required or used.
\end{remark}

\begin{definition}\label{def:start}
For \(X:\U\), the state \(\start D(X):\Coh D\) has rows
\(L_p=(\faces 1p\to X)\), restriction by precomposition,
\(F_s(a)=\lambda v.\,a(s\circ v)\), and constant cells. More
generally, let \src{Data3} be the type of triples \((X,E_1,E_2)\) with
\(E_1:(\faces 12\to X)\to\U\) and \(E_2:R_2(3)\to\U\), where
\begin{align*}
R_1(p)&=(\faces 1p\to X), &
R_2(p)&=\textstyle\sum_{x:R_1(p)}\prod_{t:\faces 2p}E_1(r_t x), &
R_3(p)&=\textstyle\sum_{y:R_2(p)}\prod_{t:\faces 3p}E_2(r_t y)
\end{align*}
and restriction \(r\) is precomposition in every component (module
\src{Strict/Rows}). The state \(\strict D(X,E_1,E_2):\Coh D\) has
rows \(R_3\), restriction \(r\), and constant cells.
\end{definition}
\formal{\src{start0}, \dots, \src{start7}; \src{strict0}, \dots, \src{strict7}}

That constant cells have the required faces is again
Proposition~\ref{prop:faces}: for these rows restriction is strictly
functorial (\src{r3-comp}, by reflexivity). This strictness is
available for an externally fixed number of layers written in function
form; it is not available for the rows produced by the step below,
whose restriction involves a transport.

\section{The step}\label{sec:step}

Fix an arity \(N\), a state \(C\) with rows \(L\), and a family
\(E:L_N\to\U\). We call \(L_N\) the \emph{matching object} of \(C\)
at \(N\).

\begin{definition}\label{def:step}
The \emph{new rows} are
\[
L^+_p=\sum_{x:L_p}\ \prod_{t:\faces Np}E(F_t\,x),
\]
a point of the old row together with one label for each face of arity
\(N\). For \(u=(x,\ell):L^+_{p_0}\) and a chain \(s_1,\dots,s_n\) as
in Definition~\ref{def:coh}, the \emph{new cell} \(K^+_n(s_1,\dots,s_n;u)\)
at coordinates \(i_1,\dots,i_{n-1}\) has first component
\(K_n(s_1,\dots,s_n;x)\,i_1\cdots i_{n-1}\), and its label at
\(t:\faces N{p_n}\) is
\begin{equation}\label{eq:kplus}
\mathsf{transp}^{\,z.\,E(K_{n+1}(s_1,\dots,s_n,t;x)\,i_1\cdots i_{n-1}\,z)}
\Bigl(\mathsf{c}_{n}\bigl(\cdots\mathsf{c}_{3}\bigl(\mathsf{c}_{2}\bigl(
\ell(s_1\circ\cdots\circ s_n\circ t)\bigr)\bigr)\cdots\bigr)\Bigr),
\end{equation}
where \(\mathsf{c}_m\) is the transport from \(0\) to \(i_{m-1}\)
(the filler of a transport) along the line
\(z\mapsto E\bigl(K_m(s_1,\dots,s_{m-1},\,s_m\circ\cdots\circ s_n\circ
t;\,x)\,i_1\cdots i_{m-2}\,z\bigr)\). For \(n=1\) there are no
\(\mathsf c_m\) and \(K^+_1=F^+\) is the new restriction.
\end{definition}
\formal{\src{Step/U0}, \dots, \src{Step/U7}}

The case \(n=1\) is the familiar one: the label of \(F^+_s(x,\ell)\)
at \(t\) is the old label at \(s\circ t\), transported along the
composition path \(K_2(s,t;x):F_{s\circ t}x\equiv F_t(F_s x)\). In the
sources (\src{Step/U0}, \src{U1}, \src{U2}; here \src{coe0 A i} is the
transport from \src{A i0} to \src{A i}, which is the identity at
\src{i0} by computation):

\begin{code}
  L⁺ : ℕ → Type
  L⁺ p = Σ (C.L p) (λ x → (t : Hom N p) → E (C.F t x))

  F⁺ : {p0 p1 : ℕ} → Hom p1 p0 → L⁺ p0 → L⁺ p1
  F⁺ s1 u = C.F s1 (fst u) , λ t →
    transp (λ z → E (C.K2 s1 t (fst u) z)) i0
      (snd u (s1 ∘ t))

  K⁺2 : {p0 p1 p2 : ℕ} (s1 : Hom p1 p0) (s2 : Hom p2 p1) (u : L⁺ p0)
     → PathP (λ j1 → L⁺ p2) (F⁺ (s1 ∘ s2) u) (F⁺ s2 (F⁺ s1 u))
  K⁺2 s1 s2 u j1 =
    C.K2 s1 s2 (fst u) j1 , λ t →
    transp (λ z → E (C.K3 s1 s2 t (fst u) j1 z)) i0
      (coe0 (λ z → E (C.K2 s1 (s2 ∘ t) (fst u) z)) j1
      (snd u (s1 ∘ s2 ∘ t)))
\end{code}

\begin{theorem}\label{thm:stepU}
Let \(n\in\{1,\dots,7\}\). For every \(N:\N\), every \(C:\Coh n\) and
every \(E:L_N\to\U\) there is a state
\[
\stepU n(N,C,E):\Coh{n-1}
\]
with rows \(L^+\), restriction \(F^+\) and cells \(K^+_2,\dots,K^+_n\)
as in Definition~\ref{def:step}. No hypothesis is made on \(E\) or on
the rows of \(C\).
\end{theorem}
\formal{\src{stepU1}, \dots, \src{stepU7}}

\begin{proof}
The content is that~\eqref{eq:kplus} is well typed and has the faces
\eqref{eq:face0} and~\eqref{eq:face1} computed with \(K^+\) and
\(F^+\); the sources give~\eqref{eq:kplus} as the definition of
\src{K⁺n} at the required nested \src{PathP} type, and the type
checker verifies the end points, for each \(n\leq 7\) separately. The
idea is as follows. The label must lie in the fibre over
\(F_t(K_n(s_1,\dots,s_n;x)\,\vec\imath\,)\), which is the face
\(\partial^1_n\) of the old cell \(K_{n+1}(s_1,\dots,s_n,t;x)\) of the
chain extended by \(t\). Its face \(\partial^0_n\) is
\(K_n(s_1,\dots,s_{n-1},s_n\circ t;x)\), so the outer transport in the
last direction \(z\) carries a label over that cell to the required
fibre. The label over \(K_n(s_1,\dots,s_n\circ t;x)\,\vec\imath\) is
in turn reached from the given label
\(\ell(s_1\circ\cdots\circ s_n\circ t)\), which lies over
\(F_{s_1\circ\cdots\circ s_n\circ t}\,x\), by moving the coordinates
\(i_1,\dots,i_{n-1}\) one at a time from \(0\): the filler
\(\mathsf c_m\) runs along the last direction of the cell \(K_m\) of
the chain in which the tail \(s_m,\dots,s_n,t\) has been composed, and
it starts at the \(\partial^0\)-face of that cell, which is where
\(\mathsf c_{m-1}\) ends. When a coordinate is \(0\) the
corresponding filler is the identity, and the remaining expression is
the formula for the chain with two adjacent maps composed; when it is
\(1\) the fillers become transports and the expression is the formula
for the split chain. Both use that the composites of face maps
occurring in the two expressions agree by computation
(Proposition~\ref{prop:faces}).
\end{proof}

The step lowers the level by one because the new cell of dimension
\(n-1\) uses the old cell of dimension \(n\). This loss is the
obstruction discussed in Section~\ref{sec:limits}.

\section{Truncated fibres and the towers}\label{sec:towers}

\subsection{The truncated step}

\begin{theorem}\label{thm:stepT}
Let \(D\in\{1,\dots,6\}\). For every \(N:\N\), every \(C:\Coh D\),
every \(E:L_N\to\U\) and every proof that each \(E(x)\) has h-level
\(D\), there is a state
\[
\stepT D(N,C,E,h):\Coh D
\]
whose underlying state of level \(D-1\) is \(\stepU D(N,C,E)\). No
hypothesis is made on the rows of \(C\).
\end{theorem}
\formal{\src{stepT1}, \dots, \src{stepT6}}

\begin{proof}
Only the top cell \(K_{D+1}\), a \(D\)-cube in \(L^+\), is missing.
Its first component is the old top cell \(K_{D+1}(s_1,\dots,s_{D+1};x)\).
Its second component must be a \(D\)-cube, over that cell, in the type
\(\prod_{t:\faces N{p}}E(F_t(-))\), with boundary prescribed by the
second components of the lower new cells (\src{fill}). The type
\(\prod_t E(F_t\,y)\) has h-level \(D\) since every fibre does
(\src{isOfHLevelΠ}), and a type of paths over a line whose end has
h-level \(m+1\) has h-level \(m\) (\src{isOfHLevelPathP'}). Applying
this once for each of the \(D\) directions, the type of \(D\)-cubes
with the prescribed boundary is contractible; \src{fill} is its
centre.
\end{proof}

For \(D=1\), where the fibres are propositions and the top cell is the
composition path, the whole construction reads:

\begin{code}
module T1 (N : ℕ) (C' : Coh1) (E : Coh1.L C' N → Type)
    (hE : (x : Coh1.L C' N) → isOfHLevel 1 (E x)) where
  private module C = Coh1 C'
  open S1 N C' E public

  fill : {p0 p1 p2 : ℕ} (s1 : Hom p1 p0) (s2 : Hom p2 p1) (u : L⁺ p0)
     → PathP (λ j1 → ((t : Hom N p2) → E (C.F t (C.K2 s1 s2 (fst u) j1))))
             (snd (F⁺ (s1 ∘ s2) u)) (snd (F⁺ s2 (F⁺ s1 u)))
  fill {p2 = p2} s1 s2 u = fst
      (isOfHLevelPathP' 0 (λ j → ((t : Hom N p2) → E (C.F t (C.K2 s1 s2 (fst u) j))))
      (isOfHLevelΠ 1 (λ t → hE _)) _ _)

stepT1 : (N : ℕ) (C : Coh1) (E : Coh1.L C N → Type)
       → ((x : Coh1.L C N) → isOfHLevel 1 (E x)) → Coh1
stepT1 N C E hE = record { low1 = stepU1 N C E
  ; K2 = λ s1 s2 u j1 →
      Coh1.K2 C s1 s2 (fst u) j1 , fill s1 s2 u j1 }
  where open T1 N C E hE
\end{code}

\begin{remark}\label{rem:rows}
The earlier layers enter only through the old top cell, which is part
of the given state. In particular the rows of \(C\) need not be
truncated: a state of level \(D\) with arbitrary rows can be extended
indefinitely by families of h-level \(D\). Only the existence of the
filler is used; its uniqueness is not.
\end{remark}

\subsection{Towers}

The recursion is written once, in the module \src{Tower/Gen}, over an
abstract type of states closed under a step. A \emph{stage} consists of an
active arity \(N\), a type \(H:\U_1\) of data, and a state for each
datum; the matching object of a datum is the row of its state at the
active arity. With \src{Fam M} the type of families over \src{M} with
fibres of h-level \src{h}:

\begin{code}
  extend : Stage → Stage
  N (extend q) = suc (N q)
  H (extend q) = Σ (H q) (λ X → Fam (matching q X))
  at (extend q) p = step (N q) (at q (fst p)) (fst (snd p)) (snd (snd p))

  run : ℕ → Stage
  run zero = record { N = N₀ ; H = Base ; at = base }
  run (suc n) = extend (run n)

  T : ℕ → Type₁
  T n = H (run n)

  M : (n : ℕ) → T n → Type
  M n X = matching (run n) X
\end{code}

We write \(\mathsf{arity}(n)\) for the active arity of the \(n\)-th
stage, so that \(\mathsf{arity}(n)=N_0+n\) (\src{arity-zero},
\src{arity-suc}, by reflexivity), and \(\mathsf{state}_n(X)\) for the
state of \(X:T_n\).

\begin{theorem}\label{thm:tower}
Let \(D\in\{1,\dots,6\}\) and \(k=D-2\). For each of the choices, listed in the table below,
of a type \src{Base} of base data, a first arity \(N_0\) and a
base state, at the levels \(D\) given there, instantiating the recursion above with \(\Coh D\) and
\(\stepT D\) gives \(T:\N\to\U_1\) and \(M:\prod_{n:\N}(T_n\to\U)\)
such that, each by reflexivity and for a variable \(n\):
\begin{enumerate}
\item \(T_0\equiv\src{Base}\);
\item \(T_{n+1}\equiv\sum_{X:T_n}\sum_{E:M_n X\to\U}\prod_{x:M_n X}
\mathsf{isOfHLevel}_D(E\,x)\);
\item for \(X:T_n\) and \((E,h)\) as in \textup{(2)}, with
\(N=\mathsf{arity}(n)\) and \(L,F\) the rows and restriction of
\(\mathsf{state}_n(X)\),
\[
M_{n+1}(X,E,h)\equiv\sum_{x:L_{N+1}}\ \prod_{t:\faces N{N+1}}E(F_t\,x).
\]
\end{enumerate}
\end{theorem}
\formal{\src{classifier}, \src{base-case}, \src{M-step} in \src{Tower/Lv1}, \dots, \src{Tower/Lv6}}

\begin{center}\small
\begin{tabular}{@{}llcll@{}}
\toprule
module & \src{Base} & \(N_0\) & base state & levels \(D\)\\
\midrule
\src{Points} & \(\U\) & 2 & \(\start D(X)\) & \(1,\dots,6\)\\
\src{Uniform2} & \(\sum_{X:\U}((\faces 12\to X)\to\U)\) & 3 &
 \(\stepU{D+1}(2,\start{D+1}X,E_1)\) & \(1,\dots,6\)\\
\src{Strict3} & \src{Data3} & 4 & \(\strict D(X,E_1,E_2)\) & \(1,\dots,6\)\\
\src{Uniform3} & \src{Data3} & 4 &
 \(\stepU{D+1}(3,\stepU{D+2}(2,\start{D+2}X,E_1),E_2)\) & \(1,\dots,5\)\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
Statements (1) and (2) are the defining equations of \src{run} and
\src{extend}; (3) unfolds the rows \(L^+\) of the step at arity
\(N+1\). The base states are states of level \(D\) by
Definition~\ref{def:start} and Theorem~\ref{thm:stepU}. \src{Uniform3}
is absent at \(D=6\) because it needs \(\stepU 8\).
\end{proof}

In \src{Points} the points are arbitrary and every layer from the
edges on is a family of \(k\)-types. In \src{Uniform2} points and
edges are arbitrary, and in \src{Strict3} and \src{Uniform3} points,
edges and triangles are arbitrary; the two differ in whether the base
is the strict presheaf of Definition~\ref{def:start} or is produced by
two untruncated steps. In all cases the truncated layers continue for
every \(n\). For \(D=6\) the generated statement reads (\src{Tower/Lv6},
module \src{Strict3}):

\begin{code}
  open TowerGen Coh6 Coh6.L 6 stepT6 (Data3) 4 (strict6) public

  classifier : (n : ℕ) → T (suc n) ≡ Σ (T n) (λ X → Σ (M n X → Type)
                                       (λ E → (x : M n X) → isOfHLevel 6 (E x)))
  classifier n = refl
\end{code}

and \src{Tower.agda} restates it, and the corresponding statement for
\src{Points}, under the names \src{S₄-suc} and \src{T₄-suc}.

Statement (3) is the Reedy form of the next matching object, expressed
through the restriction of the state itself. It does not by itself
say that \(M_n\) is the type of boundaries one would write out explicitly;
that is the subject of Section~\ref{sec:match}.

\subsection{A cap of arbitrary layers}

Since each untruncated step uses up one level, a state of level \(D\)
admits finitely many further arbitrary layers.

\begin{proposition}\label{prop:cap}
Let \(D\in\{1,\dots,6\}\). For every \(N\) and every \(C:\Coh D\)
there is a type \src{CapData}\({}:\U_1\) of \(D+2=k+4\) successive
families of arbitrary small types: \(E_1\) over the row \(L_N\) of \(C_D=C\); for \(1\leq j\leq D\),
\(E_{j+1}\) over the row at \(N+j\) of
\(C_{D-j}=\stepU{D-j+1}(N+j-1,C_{D-j+1},E_j)\); and a last family over
the new rows \(L^+_{N+D+1}\) of the step at arity \(N+D\) with
\(E_{D+1}\) over \(C_0\), for which only rows are formed. For every tower of Theorem~\ref{thm:tower},
\(\src{Capped}(n)=\sum_{X:T_n}\src{CapData}(\mathsf{arity}(n),
\mathsf{state}_n X)\).
\end{proposition}
\formal{\src{CapData} in \src{Tower/Cap1}, \dots, \src{Tower/Cap6}; \src{Capped}}

This is a type of data only. There is no tower equation above the cap,
and the capped layers are not compared with explicit boundaries.

\section{Matching objects and explicit boundaries}\label{sec:match}

To check that the matching objects are the intended ones, the
boundaries of the edge, the triangle and the tetrahedron are defined
directly, without face maps (\src{Boundary.agda}). Let \(X:\U\),
\(E:X\times X\to\U\) and \(T:B_2\to\U\). Then \(B_1=X\times X\); \(B_2\) is the type of triples of points
\((x_0,x_1,x_2)\) with elements of \(E(x_0,x_1)\), \(E(x_0,x_2)\) and
\(E(x_1,x_2)\); and \(B_3\) is the type of four points, six edges and
four triangles on matching edges:

\begin{code}
  EdgesOf4 : X × X × X × X → Type
  EdgesOf4 (x0 , x1 , x2 , x3) =
    (E (x0 , x1) × (E (x0 , x2) × E (x0 , x3))) × ((E (x1 , x2) × E (x1 , x3)) × E (x2 , x3))

  Sk4 : Type
  Sk4 = Σ (X × X × X × X) EdgesOf4

  tri012 tri013 tri023 tri123 : Sk4 → B₂
  tri012 ((x0 , x1 , x2 , x3) , ((e01 , (e02 , e03)) , ((e12 , e13) , e23)))
    = (x0 , x1 , x2) , ((e01 , e02) , e12)
  tri013 ((x0 , x1 , x2 , x3) , ((e01 , (e02 , e03)) , ((e12 , e13) , e23)))
    = (x0 , x1 , x3) , ((e01 , e03) , e13)
  tri023 ((x0 , x1 , x2 , x3) , ((e01 , (e02 , e03)) , ((e12 , e13) , e23)))
    = (x0 , x2 , x3) , ((e02 , e03) , e23)
  tri123 ((x0 , x1 , x2 , x3) , ((e01 , (e02 , e03)) , ((e12 , e13) , e23)))
    = (x1 , x2 , x3) , ((e12 , e13) , e23)

  TrianglesOf4 : Sk4 → Type
  TrianglesOf4 s = ((T (tri012 s) × T (tri013 s)) × T (tri023 s)) × T (tri123 s)

  B₃ : Type
  B₃ = Σ Sk4 TrianglesOf4
\end{code}

The families on the matching objects are obtained from the explicit
families by composing with the previous isomorphism. This is the form
of data for which the comparisons are proved.

\begin{theorem}\label{thm:e}
For \(X\), \(E\), \(T\) as above, put \(E_1=E\circ e_0\) and
\(E_2=T\circ e_1\), and let \(R_2,R_3\) be the strict rows of
Definition~\ref{def:start} for \((X,E_1,E_2)\). There are isomorphisms
\[
e_0:(\faces 12\to X)\iso B_1,\qquad
e_1:R_2(3)\iso B_2,\qquad
e_2:R_3(4)\iso B_3 .
\]
Moreover \(e_0(m)\equiv(m\,v_0,m\,v_1)\) for the two vertices
\(v_0,v_1:\faces 12\), and \(e_1(y)\) consists of the values of \(y\)
at the three vertices and the three edges of the triangle, the edge
labels being transported to the prescribed end points; both by
reflexivity.
\end{theorem}
\formal{\src{e₀}, \src{e₁}, \src{e₂}; \src{e₀-fun}, \src{e₁-fun}}

\begin{proof}
Each product over face maps is replaced by a finite product
(Proposition~\ref{prop:enum}(4)). A factor then lies in the fibre over
a restriction such as \(x\circ(t\circ v_0)\), and is transported along
the incidence \(t\circ v_0\equiv a\) to the fibre over the named
vertex; the incidences are proved by computing codes
(Proposition~\ref{prop:enum}(3)). Finally the base is changed along
the isomorphism of the previous dimension, which uses the half-adjoint
correction of an isomorphism (\src{HAE}, \src{Σ-cong-fst}). For
\(e_2\) one must also know that the boundary of each triangular face
of a row at arity \(4\), computed through \(e_1\) after restriction,
is the corresponding triangle \src{tri012}, \dots, \src{tri123} of the
explicit skeleton; this is \src{key}, which reduces to an equation
between shapes in the tetrahedron (\src{face012}, \dots,
\src{face123}), again proved by computing codes.
\end{proof}

The rows of the towers are produced by the uniform step and not by
the strict formula. Up to the triangles the difference is a transport
along a constant line.

\begin{proposition}\label{prop:us}
Let \((X,E_1,E_2):\src{Data3}\) and let \(R^{u}(p)\) be the new rows
\(L^+_p\) of the step at arity \(3\) with \(E_2\) over
\(\stepU 1(2,\start 1X,E_1)\), whose rows are \(R_2\) by reflexivity.
Then \(R^u(p)\iso R_3(p)\) for every \(p\).
\end{proposition}
\formal{\src{uniform≅strict}}

\begin{theorem}\label{thm:levels}
Let \(D\in\{1,\dots,6\}\), and let \(X\), \(E\), \(T\), \(E_1\),
\(E_2\) be as in Theorem~\ref{thm:e}.
\begin{enumerate}
\item Suppose that \(E\) and \(T\) have fibres of h-level \(D\), and
let \(X_1=(X,E_1,\dots)\) and \(X_2=(X_1,E_2,\dots)\) be the resulting
elements of \(T_1\) and \(T_2\) in the tower \src{Points}. Then
\[
M_0(X)\iso B_1,\qquad M_1(X_1)\iso B_2,\qquad M_2(X_2)\iso B_3
\]
(\src{M₀≅B₁}, \src{M₁≅B₂}, \src{M₂≅B₃}).
\item In the tower \src{Strict3}, with no hypothesis on \(E\) and
\(T\), \(M_0(X,E_1,E_2)\iso B_3\) (\src{M₀≅B₃}).
\item For \(D\leq 5\), in the tower \src{Uniform3}, with no hypothesis
on \(E\) and \(T\), \(M_0(X,E_1,E_2)\iso B_3\) (\src{M₀≅B₃}).
\end{enumerate}
\end{theorem}
\formal{\src{PointsBoundary}, \src{Strict3Boundary}, \src{Uniform3Boundary} in \src{Compare/Lv1}, \dots, \src{Compare/Lv6}}

\begin{proof}
The matching objects in question are, by computation, the types
\(\faces 12\to X\), \(R_2(3)\), and \(R^u(4)\) or \(R_3(4)\). The
isomorphisms are \(e_0\), \(e_1\), and \(e_2\), the last one preceded
by Proposition~\ref{prop:us} at \(p=4\) where the rows are uniform.
\end{proof}

\begin{proposition}\label{prop:data}
Let \src{Explicit} be the type of triples \((X,E,T)\) with
\(E:X\times X\to\U\) and \(T:B_2(X,E)\to\U\), and let
\(\iota(X,E,T)=(X,E\circ e_0,T\circ e_1)\). There is an isomorphism
\(\src{Explicit}\iso\src{Data3}\) whose underlying map is \(\iota\) by
reflexivity.
\end{proposition}
\formal{\src{dataIso}, \src{dataIso-fun}}

Thus every element of \src{Data3} is, up to a path, of the form for
which Theorem~\ref{thm:levels} is stated. The proposition does not
include the truncation hypotheses of part~(1).

\paragraph{One stage further.} Let \(E_3:R_3(4)\to\U\) and let
\(R_4(p)=\sum_{z:R_3(p)}\prod_{t:\faces 4p}E_3(r_t z)\) be the strict
rows of four layers (\src{Compare3.agda}). At this stage the
restriction of the uniform step uses, for the first time, a
composition path that is not constant.

\begin{theorem}\label{thm:stage3}
Let \(R^{u}_4(p)\) be the new rows of the step at arity \(4\), over
\(\stepU 1(3,\stepU 2(2,\start 2X,E_1),E_2)\), with the family
\(E_3\circ\src{uniform≅strict}_4\). Then \(R^u_4(p)\iso R_4(p)\) for
every \(p\). Consequently, for \(D\in\{2,\dots,6\}\), if \(E_1\),
\(E_2\), \(E_3\) have fibres of h-level \(D\) and \(X_3:T_3\) is the
resulting element of the tower \src{Points}, then \(M_3(X_3)\iso
R_4(5)\).
\end{theorem}
\formal{\src{uniform4≅strict}; \src{PointsStage3.M₃≅R4} in \src{Compare/Lv2}, \dots, \src{Compare/Lv6}}

\begin{proof}
One must show that the isomorphism of Proposition~\ref{prop:us}
commutes with restriction along \(t:\faces 4p\) up to a path
(\src{nat}). All restrictions of a row of edges along composites
differ by transports along constant lines; \src{G} is a square of two
such transports, the composition path of the stage of the edges is one
of its edges by reflexivity (\src{c-is}), and \src{nat} is written
out from this square. For \(D\geq 2\) the cells of dimension below
\(D\) of the truncated step are those of the uniform step, so
\(M_3(X_3)\) is \(R^u_4(5)\) by computation.
\end{proof}

\begin{remark}[The case \(k=-1\)]\label{rem:prop}
For \(D=1\) the composition path of the truncated step is itself the
top cell, hence the filler supplied by propositionality of the fibres
and not the transport formula~\eqref{eq:kplus}. The restriction of the
state after the triangles uses this path, so \(M_3\) in the tower
\src{Points} is not convertible with \(R^u_4(5)\), and
\src{PointsStage3} is not generated at this level. The comparisons of
\(M_0\), \(M_1\), \(M_2\) are unaffected, since they involve only the
composition path of the start. We expect an isomorphism \(M_3\iso
R_4(5)\) to hold for \(D=1\) as well; it is not formalised.
\end{remark}

\begin{remark}[What is not shown]\label{rem:notshown}
(a)~The identification of \(R_4(5)\) with an explicit \(B_4\) (five
points, ten edges, ten triangles, five tetrahedra) is not done. For
\(n\geq 4\) nothing is proved about \(M_n\) beyond
Theorem~\ref{thm:tower}(3).
(b)~The comparisons are isomorphisms in the sense of the conventions.
They are not shown to be equivalences with contractible fibres. That
every isomorphism is such an equivalence is standard, and is proved in
\src{Resolution.agda} (\src{isoToEquiv}), but it is not instantiated
at these isomorphisms.
\end{remark}

\section{A resolution by a higher inductive type}
\label{sec:res}

The step of Section~\ref{sec:step} consumes a cell because the new
label at \(t\) must be \emph{moved} along the old cell. One can avoid
moving labels by storing a label not for every face map \(t:\faces
Np\) but for every \emph{list} of composable face maps from \(N\) to
\(p\), with a path identifying a composite with the two-step list.
This is the higher inductive type \(W\) of \src{Resolution.agda}:

\begin{code}
data W (k : ℕ) : ℕ → Type where
  nil  : W k k
  cons : {d m : ℕ} → Hom d m → W k d → W k m
  γ    : {e d m : ℕ} (s : Hom d m) (l : Hom e d) (w : W k e)
       → cons (s ∘ l) w ≡ cons s (cons l w)
\end{code}

A state is now only \((L,F,c)\) with \(c\) the composition path (the
record \src{St}, which has the data of \src{Coh1}). The type \(W\) acts on
it by recursion, the path constructor being sent to \(c\), and the
step is precomposition with the constructors:

\begin{code}
act : (C : St) {k m : ℕ} → W k m → L C m → L C k
act C nil x = x
act C (cons s w) x = act C w (F C s x)
act C (γ s l w i) x = act C w (c C s l x i)

module _ (N : ℕ) (C : St) (E : L C N → Type) where
  L⁺ : ℕ → Type
  L⁺ p = Σ (L C p) (λ x → (w : W N p) → E (act C w x))

  step : St
  L step = L⁺
  F step s u = F C s (fst u) , λ w → snd u (cons s w)
  c step s l u i = c C s l (fst u) i , λ w → snd u (γ s l w i)
\end{code}

There is no transport and no higher cell, and the type of states is
closed under the step for arbitrary \(E\).

\begin{theorem}\label{thm:res}
Running the recursion of Section~\ref{sec:towers} with this step, from
\(\U\) at arity \(2\) with the start \(L_p=(\faces 1p\to X)\), gives
\(G:\N\to\U_1\) and \(GM:\prod_{n}(G_n\to\U)\) with, by reflexivity
and for a variable \(n\),
\[
G_0\equiv\U,\qquad G_{n+1}\equiv\sum_{X:G_n}(GM_n X\to\U),
\]
and \(GM_0(X)\equiv(\faces 12\to X)\),
\(GM_1(X,E)\equiv\sum_{x:\faces 13\to X}\prod_{w:W_{2,3}}E(\mathsf{act}_w x)\).
\end{theorem}
\formal{\src{extension}, \src{base-case}, \src{GM₀}, \src{GM₁}}

This has the form of the equation asked for in the problem, with
arbitrary fibres. It is not a solution, because \(GM_n\) is not shown
to be, and in general should not be expected to be, the type of
boundaries: a label is a dependent function on \(W_{N,p}\), and \(W\)
is not a set.

\begin{theorem}\label{thm:junk}
For every face map \(t:\faces km\), the two paths
\[
p_1=\gamma(\mathsf{id},\mathsf{id},\mathsf{cons}\,t\,\mathsf{nil}),
\qquad
p_2=\mathsf{cons}\,\mathsf{id}\,(\gamma(\mathsf{id},t,\mathsf{nil}))
\]
in \(W_{k,m}\), both from
\(\mathsf{cons}\,\mathsf{id}\,(\mathsf{cons}\,t\,\mathsf{nil})\) to
\(\mathsf{cons}\,\mathsf{id}\,(\mathsf{cons}\,\mathsf{id}\,(\mathsf{cons}\,t\,
\mathsf{nil}))\), are not equal: \((p_1\equiv p_2)\to\bot\).
\end{theorem}
\formal{\src{parallel-distinct}}

\begin{proof}
There is a map \src{wind} from \(W_{k,m}\) to the circle which sends
the point constructors to the base point and the path
\(\gamma(s,l,w)\) to the constant path if \(w\) is \src{nil} and to
the loop if \(w\) is a \src{cons}. It
sends \(p_1\) to the loop and \(p_2\) to the constant path. The loop
is not constant (\src{loop≢refl}), by the usual argument with the
double cover given by univalence for the negation of booleans.
\end{proof}

So \(W\) has the two-cells of an associativity constraint missing: the
two ways of resolving a list of three maps are different paths. A
label over \(W_{N,p}\) therefore contains, besides its values at face
maps, its action on paths that the intended boundary does not have.
The tower is thus strictly functorial at the price of spurious data.
To remove the spurious paths one would have to add to \(W\) a two-cell for every
chain of three maps, a three-cell for every chain of four, and so on,
that is, all the cells of Definition~\ref{def:coh}; truncating \(W\)
instead amounts to truncating the fibres. The following are
\emph{argued only} and not formalised: that the matching objects
\(GM_n\) are the intended ones when the fibres are sets; that the
analogous resolutions with cells up to a given dimension have spurious
paths only above it; and that the pair of Theorem~\ref{thm:junk}, which is
stated with identity maps, has analogues for chains of arbitrary face
maps (the same map \src{wind} would separate them). The only uses of
higher inductive types and of univalence in the development are in
this section.

\section{Cost and limits}\label{sec:limits}

\subsection{Cost per level}

Table~\ref{tab:cost} gives the wall time and peak resident memory of
checking each generated module, with the interfaces of its imports
already present, taken from one complete run of \src{check.sh}
(\src{logs/check-all.txt}). The whole run of 62 modules takes 133
seconds. The logs do not record the hardware.

\begin{table}[ht]
\centering
\begin{tabular}{crrrrrr}
\toprule
 & \multicolumn{2}{c}{record \(\Coh n\)} &
   \multicolumn{2}{c}{\(\stepU n\)} &
   \multicolumn{2}{c}{\(\stepT n\)}\\
\(n\) & time (s) & mem.\ (MB) & time (s) & mem.\ (MB) & time (s) & mem.\ (MB)\\
\midrule
1 & 0.18 & 66 & 0.15 & 66 & 0.19 & 66\\
2 & 0.22 & 65 & 0.20 & 66 & 0.31 & 76\\
3 & 0.24 & 67 & 0.34 & 76 & 0.65 & 120\\
4 & 0.40 & 86 & 0.74 & 109 & 2.35 & 386\\
5 & 0.95 & 146 & 2.17 & 255 & 10.64 & 1821\\
6 & 2.63 & 365 & 7.37 & 808 & 44.90 & 6829\\
7 & 8.91 & 1386 & 26.06 & 2613 & \multicolumn{2}{c}{not checked}\\
\bottomrule
\end{tabular}
\caption{Checking time and peak memory per level
(\src{Coherent/C}\(n\), \src{Step/U}\(n\), \src{Truncated/T}\(n\)).
The top cell at level \(n\) is an \(n\)-cube; \(\stepT n\) is the step
for fibres that are \((n-2)\)-types.}\label{tab:cost}
\end{table}

From level \(4\) to level \(7\) the time grows per level by factors
\(2.4\), \(2.8\), \(3.4\) for the records and \(2.9\), \(3.4\),
\(3.5\) for the untruncated step. From level \(3\) to level \(6\) the
time of the truncated step grows by \(3.6\), \(4.5\), \(4.2\) and its
memory by \(3.2\), \(4.7\), \(3.8\). The source text is small and
grows more slowly: the modules of \(\stepT 1,\dots,\stepT 6\) have
1.3, 1.7, 2.2, 3.0, 4.0 and 5.4~kB. We expect the cost to lie in
normalising the nested \src{PathP} types and the iterated transports;
we have not profiled it.

The truncated step at level \(7\), for fibres that are \(5\)-types,
was attempted with the same command, whose heap limit is 8~GB. It did
not finish: the process was stopped after 545 seconds at the limit
(\src{logs/Truncated\_T7.log.time}). It was not rejected by the type
checker, and the module is not part of the sources. We expect, but
have not checked, that it fails only for lack of memory. So \(k=5\) is
not reached.

\subsection{Limits}

\paragraph{Cubical type theory.} The development is carried out in
cubical type theory. The type theory of the book~\cite{hott} does
include univalence and higher inductive types, and types of squares and
cubes with prescribed boundary are definable there as iterated dependent
identity types. What the present construction uses beyond it is the
judgemental structure of paths: that a path applied at an end point
computes to that end point, and that transport in \(\Sigma\)- and
\(\Pi\)-types reduces. The faces of~\eqref{eq:kplus} hold by computation
only because of these rules. In the type theory of the book they would
hold up to identifications, which would have to be carried as further
data and made coherent in turn. We do not know whether the construction
can be transferred, for instance by a conservativity result for cubical
type theory over the type theory of the book, and we make no claim
there. A theorem of the same shape in the type theory of the book with
a univalent universe is the main theorem of~\cite{towers}, proved by
other means.

\paragraph{A schema in the level.} Each \(\Coh D\), each
\(\stepU n\) and each \(\stepT D\) is a separate generated definition.
Within a level, the tower is indexed by an internal natural number and
its equation holds for a variable index; the level itself is external.
There is no internal statement quantifying over \(D\), and the general
pattern is checked only for the instances listed: records and
untruncated step for \(n\leq 7\), truncated step and towers for
\(D\leq 6\). That the generator's formulas are well typed for every
\(D\) is argued, not proved.

\paragraph{Matching objects.} The matching objects are compared with
explicit boundaries only at the first three stages, and with the
strict Reedy formula at the fourth for \(k\geq 0\)
(Remarks~\ref{rem:prop} and~\ref{rem:notshown}). The capped layers of
Proposition~\ref{prop:cap} are not compared with anything.

\paragraph{No sharpness.} We prove no lower bound: nothing here shows
that the truncation hypothesis is necessary for \(\Coh D\) to be
closed under the step, and the uniqueness of the top cells is not
established or used. Sharpness results for a different encoding are
in~\cite{towers}.

\paragraph{Why the method does not reach arbitrary fibres.} The
untruncated step produces the new cell of dimension \(n-1\) from the
old cell of dimension \(n\): it consumes one more cell than it
produces. With cells up to a fixed dimension \(D\) the top cell is
therefore missing after every step, and it is restored by the
truncation hypothesis and by nothing else in this development. A type
of states closed under the untruncated step would have to contain the
cells of \emph{all} dimensions. Such a state is a homotopy-coherent
presheaf on the face maps. To define it internally one needs, for a
variable \(n\), the type of the \(n\)-th cell, which is a type of
cubes whose boundary is assembled from all the earlier cells. Giving
that family of types by a single recursion on \(n\) is a coherence
problem of the same kind as the definition of semisimplicial types
itself, and we do not know how to solve it. Section~\ref{sec:res} shows the effect of leaving the cells
out. This paragraph is an explanation, not a theorem.

\section{Formalisation}\label{sec:formal}

The sources are available at
\url{https://github.com/ericschmid-uchicago/cubical-towers}.
They consist of 62 modules
(about 3500 lines) using no library: \src{Prelude.agda} builds what is
needed from the cubical primitives of Agda. Every module is checked
with Agda~2.8.0 by
\begin{center}
\src{agda --cubical --safe --no-libraries --warning=error}
\end{center}
and the sources contain no postulates, holes, or termination,
positivity or rewriting pragmas. Running \src{./check.sh} in that directory deletes all
interface files, checks the modules one at a time in dependency order
with a heap limit of 8~GB, prints the exit status, time and peak
memory of each, and searches the sources for the forbidden constructs.

Of the 62 modules, 48 are generated by the script \src{gen.py} (461
lines of Python) and 14 are written directly. The command
\src{python3 gen.py 7 6} writes the records, untruncated steps and
strict bases up to level \(7\) and the truncated steps, caps, towers
and comparisons up to level \(6\). The generator contains the face
formulas \eqref{eq:face0} and~\eqref{eq:face1} once, as a function
producing the nested \src{PathP} type of a cell, and uses it for the
records, for the types of the new cells and for the types of the
fillers. The generated text is ordinary Agda, checked like the rest;
the generator is not trusted.

\begin{center}\small
\begin{tabular}{lll}
\toprule
module & contents & statements\\
\midrule
\src{Prelude} & paths, h-levels, isomorphisms & \\
\src{Faces} & face maps & Prop.~\ref{prop:faces}\\
\src{Enum} & codes, finite products & Prop.~\ref{prop:enum}\\
\src{Coherent/C0}--\src{C7}\(^*\) & records \src{Coh}, starts &
  Def.~\ref{def:coh}, \ref{def:start}\\
\src{Step/U0}--\src{U7}\(^*\) & untruncated step & Thm.~\ref{thm:stepU}\\
\src{Truncated/T1}--\src{T6}\(^*\) & truncated step & Thm.~\ref{thm:stepT}\\
\src{Strict/Rows}, \src{Strict/B0}--\src{B7}\(^*\) & strict rows and base &
  Def.~\ref{def:start}\\
\src{Tower/Gen} & generic recursion & \\
\src{Tower/Lv1}--\src{Lv6}\(^*\), \src{Tower} & towers &
  Thm.~\ref{thm:tower}\\
\src{Tower/Cap1}--\src{Cap6}\(^*\) & caps & Prop.~\ref{prop:cap}\\
\src{Boundary} & \(B_1,B_2,B_3\); \(e_0,e_1,e_2\) & Thm.~\ref{thm:e}\\
\src{Compare} & uniform and strict rows; data &
  Prop.~\ref{prop:us}, \ref{prop:data}\\
\src{Compare3} & four layers & Thm.~\ref{thm:stage3}\\
\src{Compare/Lv1}--\src{Lv6}\(^*\) & comparisons per level &
  Thm.~\ref{thm:levels}, \ref{thm:stage3}\\
\src{Resolution} & the type \(W\) &
  Thm.~\ref{thm:res}, \ref{thm:junk}\\
\bottomrule
\end{tabular}

\smallskip
{\small \(^*\) generated. The modules \src{Coherent}, \src{Step},
\src{Truncated} and \src{Everything} only re-export or import the
others.}
\end{center}

\section*{Acknowledgements}
I thank Anton Setzer and Neil Ghani for their support. I am grateful
to my partner, Alyssa Van Denburg, and to my mother, Kavita Tyler, for
their support and encouragement throughout this work. I used
Anthropic's Claude Code to help develop the formalisation and draft
the text.

\medskip
{\small
\noindent\hspace*{\parindent}\textsc{University of T\"ubingen,
Mathematisch-Naturwissenschaftliche Fakult\"at,
Promotionsfach Informatik}\par
\noindent\hspace*{\parindent}\textit{Email address}: \texttt{eric.schmid@kodamai.com}\par}
\end{document}